\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\hypersetup{pdfauthor={},pdftitle={Directed diameter and subquadratic synchronization on cyclic groups},pdfcreator={},pdfsubject={},pdfkeywords={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Zn}{\mathbb Z/n\mathbb Z}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Ce}{\v Cern\'y}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rt}{\operatorname{rt}}

\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\title{Directed diameter and subquadratic synchronization on cyclic groups}
\author{}\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix translations generating a cyclic group of order $n$ and allow
arbitrary further letters making the automaton synchronizing.
We prove that the largest possible reset threshold is $o(n^2)$
along a sequence if and only if the directed diameter $D$ of the
prescribed translations is $o(n)$. A single idempotent of defect one
suffices for the lower bound. We determine its reset threshold
exactly in the chosen generators. For the upper bound we use a
filtration by the number of additional letters, two successive averages
over a cyclic quotient, and short relations in the generators.
We also characterize the obstruction to subquadratic synchronization
by bounded steps on quotients with bounded kernel.
If the translation alphabet is inverse-closed, a reciprocal polynomial
identity yields the sharp asymptotic maximum $(1/2+o(1))n^2$.
For a fixed set of positive integer jumps of greatest common divisor
one and maximum $b$, we obtain leading terms $n^2/b$ and $n^2/(2b)$
with forward steps and with both directions, respectively.
An arithmetic refinement gives a separate proof of the sharp
$(n-1)^2$ bound in the cyclic case of Thompson's regular-cluster
theorem.
\end{abstract}

\section{The extremal problem}

Let $G=\Zn$ with $n\ge 2$ and let $A\subset G\setminus\{0\}$
generate $G$. Its letters send $x$ to $x+a$ for $a\in A$. Put
\[
 \ell_A(g)=\min\{j\ge 0:g=a_1+\cdots+a_j,\ a_i\in A\},
 \qquad D(A)=\max_{g\in G}\ell_A(g).
\]
The empty sum is allowed. These lengths are directed. No translation letter for
$-a$ is supplied unless it is in $A$.

A \emph{completion} adds any set of maps $G\to G$ to these letters.
The automaton is synchronizing if some word sends all states to a
single state. Such a word is a reset word, and $\rt$ denotes the least
length of a reset word. Define
\[
 R(A)=\max\{\rt(\mathcal A):\mathcal A
       \text{ is a synchronizing completion of }A\}.
\]
The maximum exists since there are finitely many transformations and
one can always add a constant. Repeated letters and an identity letter
are immaterial. A uniform maximum permits a question about the
translation alphabet itself. Which alphabets admit \emph{any}
completion with a quadratic reset threshold?

\begin{theorem}\label{th:main}
For every sequence of cyclic groups of orders $n\to\infty$ and
generating alphabets $A=A_n$ one has
\[
            R(A)=o(n^2)\quad\Longleftrightarrow\quad D(A)=o(n).
\]
More precisely, writing $\tau(n)$ for the number of positive divisors of
$n$ and $D=D(A)$, one has
\begin{equation}\label{eq:rough}
 n-1+(n-2)D/3\ \le R(A)\le\
 1+(n-2)(\tau(n)-1)(D+1).
\end{equation}
For every $0<\epsilon<1$ and $n$ sufficiently large, uniformly in $A$,
\begin{equation}\label{eq:fine}
 R(A)\ll_\epsilon n^2
 \left(\frac{D}{n}+\frac{\log\log n}{\log n}\right)^{1-\epsilon}.
\end{equation}
\end{theorem}

For inverse-closed $A$ the conclusions can be sharpened. We prove
in Theorem~\ref{th:symmetric} that the largest possible $R(A)$ over
such alphabets is $(1/2+o(1))n^2$. Only the distinguished translation
alphabet is required to be inverse-closed. The additional letters
are entirely unrestricted.

The estimate \eqref{eq:rough} alone determines the polynomial exponent
of $R(A)$ from that of $D$. For instance if $D=n^{\delta+o(1)}$ with
$0\le\delta\le 1$, then $R(A)=n^{1+\delta+o(1)}$. Its divisor factor
can overwhelm an arbitrarily slow decay of $D/n$. This is where
\eqref{eq:fine} is useful.

\begin{theorem}\label{th:structure}
For a sequence as in Theorem~\ref{th:main},
$\limsup R(A)/n^2>0$ if and only if on an infinite subsequence there
are surjections
\[
 \pi:G\longrightarrow \Z/m\Z,\qquad
 |\ker\pi|\le C,\qquad
 \pi(A)\subseteq\{-C,-C+1,\ldots,C\}\pmod m
\]
for a single constant $C$.
\end{theorem}

Here the identification of the quotient with residues is part of the
conclusion. A long directed diameter forces bounded signed steps on
a cycle comparable in size to the entire state set. Conversely, even
allowing arbitrary unused states in each fibre, these steps force a
long diameter and there exists a slow completion.

\subsection{Relation to earlier work}

The classical conjecture of \Ce{} asks for a reset word of length
at most $(n-1)^2$ in every synchronizing automaton on $n$ states
\cite{Cerny,Volkov}. Dubuc proved this for an alphabet containing a
full cycle \cite{Dubuc}. In Steinberg's terminology a group is a
\Ce{} group if the bound holds for every synchronizing completion of
each generating translation alphabet. His Conjecture~2
\cite[Section 6]{Steinberg} concerns cyclic groups. For example,
the translations by $2$ and $3$ modulo $6$ generate all translations
even though neither input is a full cycle.

Thompson's preprint \cite[Theorems 1.1 and 1.2]{Thompson} states
a result for regular clusters. Taking the cluster to be the whole
state set and the tail length to be zero gives the length-$n$
extension bound and the \Ce{} bound for \emph{all} finite groups.
We therefore treat the following as a previously stated result and
give an alternative proof in Sections~\ref{sec:exact}
through~\ref{sec:three}. Neither of the preceding theorems depends
on it.

\begin{theorem}[Cyclic case of Thompson's bound]\label{th:exact}
For every synchronizing completion of $A$, every nonempty proper
$S\subset G$ has a word $w$ of length at most $n$ with
$|w^{-1}S|>|S|$. Consequently $R(A)\le(n-1)^2$.
\end{theorem}

Steinberg's ascending chain and rational representation method
\cite[Sections 2--3]{Steinberg} is our starting point.
For context on diameter bounds for permutation letters see
\cite[Section 9]{ACS} and, for the full transformation monoid,
\cite{Gonze}. Su \cite{Su} uses a modular argument and a diameter
estimate for $p$-groups. Rystsov \cite{Rystsov} studies the monoids
generated by a regular group and a simple idempotent, including a
maximization over generating sets. We keep the translation generators
fixed in the length formula below. Our upper estimates apply when the
extra letters are arbitrary.

The quantitative question in Theorem~\ref{th:main} calls for bounds that
can become much smaller than $n$ per extension. We consider the
translations inserted between successive extra letters as independent
variables. Averaging first on a quotient and then separating the
characters over its fibres gives a length bound with two terms.
One charges for reaching the fibres and the other for separating
characters with equal restrictions. Short integer relations select a
quotient in which both terms can be estimated.

\section{The cost of adding a single simple idempotent}\label{sec:lower}

For $d\ne0$ let $e_d$ send $0$ to $d$ and fix all other states.
We call $d$ a unit if it generates $G$ additively.

\begin{proposition}\label{prop:lower}
The alphabet $A\cup\{e_d\}$ is synchronizing precisely when $d$ is a
unit. In that case its reset threshold is
\begin{equation}\label{eq:idempotent}
             n-1+(n-2)\ell_A(-d).
\end{equation}
\end{proposition}
\begin{proof}
If $d$ is a nonunit, every letter induces a permutation of the cosets
of $\langle d\rangle$, of which there are at least two. Suppose now
that $d$ is a unit. In the cyclic order with successor $x+d$, every
nonempty proper interval has a unique first element. Starting with a
singleton and taking full inverse images in reverse word order,
the sets remain intervals, allowing the empty set and the whole group.
Indeed, translation moves both endpoints by the same amount. For $e_d$
only membership of $0$ can change. It is added when $d$ is present
and $0$ absent, and removed in the opposite situation. An addition puts
$0$ at the beginning of the interval and a removal deletes its last
element.

An increase therefore requires the first element to be $d$.
Start at $\{d\}$, increase once, and between subsequent increases take
the inverse image under a shortest translation word for $-d$.
This makes the first element $d$ again. After $n-1$ increases the
set is $G$, proving the upper bound.

For the reverse inequality follow any reset word backwards from its
unique image. It never produces the empty set. Stop on first reaching
$G$. At least $n-1$ increases are necessary. Between any two successive
increases the first element changes from $0$ to $d$. Even if there are
decreases, these remove only the last element. Thus the translations
in each gap have total displacement $-d$, at a cost of at least
$\ell_A(-d)$. These disjoint gaps give \eqref{eq:idempotent}.
\end{proof}

Every residue modulo $n$ is a sum of at most three units. For odd $n$
use two. At each prime divisor $p$ choose the first summand different
from both zero and the target modulo $p$, and apply the Chinese
remainder theorem. For even $n$ the same construction works for even
targets, choosing an odd first summand. For odd targets subtract the
unit $1$ first. Subadditivity of $\ell_A$ now gives a unit $-d$ with
$\ell_A(-d)\ge D/3$, or at least $D/2$ for odd $n$. This proves the
lower bound in \eqref{eq:rough}.

\begin{example}
For $A=\{1\}$ and $d=1$ the formula is $(n-1)^2$. For
$A=\{1,\ldots,k\}$, $1\le k<n$, the same choice gives
$n-1+(n-2)\lceil(n-1)/k\rceil$, since the directed distance to
$n-1$ is the diameter. Thus a single idempotent exhibits a full
range of threshold growth rates.
\end{example}

\section{Filtration by additional letters}\label{sec:layers}

We fix a synchronizing completion and a nonempty proper subset
$S\subset G$. We may designate any generating subset of the translation
letters as the distinguished letters. In this section call it $A$ and
call all remaining letters extra. We use the positive word metric of
the distinguished set.

A word acts on states on the right, so $x(uv)=(xu)v$. For functions
on $G$ let $\rho(w)f(x)=f(xw)$. Thus
$\rho(uv)=\rho(u)\rho(v)$. Let $\sigma$ be the sum of all
coordinates and put
\[
 f=\ind_S-\frac{|S|}{n}\ind_G,\qquad
 \sigma\rho(w)f=|w^{-1}S|-|S|.
\]
A positive value means that $w$ extends $S$. If every nonempty proper
set has an extension of length at most $E$, then
\begin{equation}\label{eq:iterate}
                     \rt\le 1+(n-2)E.
\end{equation}
In fact some letter is noninjective, so a singleton has a preimage
of size at least two at cost one. Each further inverse image
strictly increases the size until all states have been reached.

\subsection{Quotients and their characters}

Let $W_{-1}=0$ and let $W_i$ be the rational span of the pullbacks
of $f$ by words with at most $i$ extra letters. All $W_i$ are
invariant under every translation since $A$ generates the finite
group as a monoid. We have $\sigma W_0=0$. A reset word gives a
nonzero constant pullback. Let $t$ be the least index with
$\sigma W_t\ne0$. All inclusions up to this index are strict.
Indeed an equality $W_i=W_{i+1}$ would give invariance under all
letters. Write
\[
 U_i=W_i/W_{i-1},\quad d_i=\dim U_i\quad(0\le i<t),\qquad
 w=\sum_{i=0}^{t-1}d_i,\quad e=n-1-w .
\]
Over $\C$ the regular action of $G$ contains one line for each
character. Each $U_i$ is a sum of such lines after scalar extension.
The sets $X_i$ of characters occurring in them are pairwise disjoint
and omit the trivial character. Over $\Q$ the group algebra is
$\Q[x]/(x^n-1)$, a product of fields indexed by the cyclotomic factors.
Thus every invariant rational subspace uses whole blocks of
characters of each exact order. In particular
\begin{equation}\label{eq:layers}
            1\le t\le \tau(n)-1 .
\end{equation}
Each nontrivial order $r\mid n$ contributes its full dimension
$\varphi(r)$ either to one $d_i$ or to $e$.

An extra letter $a$ induces a map $U_i\to U_{i+1}$ for $i<t-1$,
and $\sigma\rho(a)$ induces a functional on $U_{t-1}$. The translates
of $f$ span $U_0$. Each later $U_i$ is spanned by translates of
extra-letter images of $U_{i-1}$, by splitting words at the outermost
extra letter. Finally at least one of the terminal functionals is
nonzero since outer translations preserve $\sigma$.

It follows that there are fixed extra letters $a_1,\ldots,a_t$ for
which the function
\begin{equation}\label{eq:path}
 P(g_0,\ldots,g_{t-1})
  =\sigma\rho(a_t)\rho(g_{t-1})\cdots
        \rho(a_1)\rho(g_0)f,\qquad g_i\in G,
\end{equation}
is nonzero somewhere. Here $\rho(g)$ denotes the translation operator.
The expression factors exactly through the displayed succession of
quotients, since dropping a layer makes the final sum vanish.
Diagonalizing each translation gives
\begin{equation}\label{eq:fourier}
 P(g_0,\ldots,g_{t-1})=
 \sum_{(\chi_i)\in\prod_i X_i}
          c_{(\chi_i)}\prod_i\chi_i(g_i).
\end{equation}
The values are real. The mean over any single position is zero,
so some value is positive. Realizing each translation in at most $D$
steps gives an extension of length at most $t(D+1)$. This proves the
upper bound in \eqref{eq:rough} by \eqref{eq:iterate} and
\eqref{eq:layers}.

\subsection{A local version of the gap bound}

On $U_i$ let $\mathcal T_i$ be the linear span of the translations.
A set of translations will be called spanning on this layer if its
operators span $\mathcal T_i$. After extending scalars, this is
equivalent to spanning the full space of diagonal matrices on $X_i$
by character orthogonality. Full rank after extension of scalars
also gives full rank over $\Q$ for the original operators.

\begin{lemma}\label{lem:local}
Suppose a set of translations of length at most $L$ spans on $U_i$
and admits a strictly positive weighted sum of its operators that is
zero there. Then $S$ has an extension of length at most
\begin{equation}\label{eq:local}
                         1+w-d_i+L .
\end{equation}
In particular $L\le d_i+e$ suffices for length at most $n$.
\end{lemma}
\begin{proof}
On any other layer $U_j$ start with the incoming spanning seeds,
namely $f$ for $j=0$ or the extra-letter images from the preceding
quotient. Their translates of length at most $d_j-1$ span. Indeed the
span starts nonzero and grows strictly with the length until invariant
under all generators. On $U_i$ the specified translations suffice by
the operator spanning hypothesis. By induction on the layers, a path
of these choices has nonzero terminal evaluation. Keep all its
choices fixed except the translation at $i$. The positive weighted
sum of the evaluations is zero, so a positive value occurs. Its cost
is at most $t+L+\sum_{j\ne i}(d_j-1)$, as required.
\end{proof}

The full group qualifies with $L=D$. Since the order-$n$ block occurs
in one layer or contributes to $e$, this gives an extension of length
at most $n$ whenever $D\le\varphi(n)$.

\section{Two successive averages}\label{sec:average}

Let $H\le G$ have order $h$ and identify $G/H$ with $\Z/m\Z$,
where $m=n/h$. Suppose there are a residue $c$, an integer $b\ge1$
and a real $L\ge0$ with the following property. Every element above
the label $c+j$ has a positive word, possibly empty, of length at most
\begin{equation}\label{eq:fibres}
                 L+j/b \qquad (0\le j<m).
\end{equation}
The same offset $c$ must work for every $j$. At layer $i$ write
\[
 q_i=\max_{\psi\in\widehat H}
             |\{\chi\in X_i: \chi|_H=\psi\}|,\qquad
 e_i=|\{\chi\in X_i: \chi|_H=1\}|.
\]
The $e_i$ here count characters. The earlier scalar $e$ counts the
unused dimension.

\begin{lemma}\label{lem:two}
Under \eqref{eq:fibres}, $S$ admits an extension of length at most
\begin{equation}\label{eq:two}
  t(L+1)+\frac1b\max\left\{m-t,\ \sum_{i=0}^{t-1}(q_i-1)\right\}.
\end{equation}
If any $e_i=0$, the term $m-t$ may be omitted.
\end{lemma}
\begin{proof}
Use the nonzero path function $P$ of \eqref{eq:path}. If no such
extension exists, then $P$ is nonpositive on every tuple of lifts
whose cost including the $t$ extra letters is within the displayed
bound.

\smallskip
\noindent\emph{First average.} Average $P$ independently over all lifts
of $c+j_i$ in each position. This kills exactly the individual character
terms of \eqref{eq:fourier} with some nontrivial restriction to $H$.
If some $e_i=0$ the average vanishes everywhere. Otherwise $t\le m-1$,
and each surviving term has the form
\[
                 C\lambda_0^{j_0}\cdots\lambda_{t-1}^{j_{t-1}}
\]
for distinct nontrivial $m$-th roots of unity. Indeed these are
characters of $G/H$ in distinct layers evaluated at a generator, with
the offset absorbed into $C$. For each term
\begin{equation}\label{eq:simplex}
 \sum_{\substack{j_i\ge0\\\sum_i j_i\le m-t}}
             \lambda_0^{j_0}\cdots\lambda_{t-1}^{j_{t-1}}=0 .
\end{equation}
To see this, take the coefficient of $z^{m-t}$ in
\[
       \frac1{(1-z)\prod_i(1-\lambda_i z)}.
\]
The denominator divides $1-z^m$, and the complementary polynomial
has degree $m-t-1$. Since $0\le m-t<m$, the coefficient vanishes.

The averages on the simplex in \eqref{eq:simplex} are nonpositive
by the length hypothesis. Their sum is zero, so each is zero.
Moreover $\sum_i e_i\le m-1$ by disjointness. Thus the whole box
$0\le j_i<e_i$ lies in this simplex. In each variable the $e_i$
possible roots are distinct. The corresponding Vandermonde matrices
are invertible, so vanishing on this box implies vanishing of the
average everywhere.

\smallskip
\noindent\emph{Second average.} Now take $0\le j_i<q_i$ at every
position. We have $q_i\le m$ since each character of $H$ has precisely
$m$ extensions to $G$. Every tuple of lifts over this new box still
has cost within \eqref{eq:two}. Its evaluation is nonpositive, with
zero mean over the lifts. Thus every such evaluation vanishes.

At position $i$ the translations so sampled span on $U_i$. In fact,
taking Fourier combinations inside one fibre separates the restriction
classes $\psi$. In any one class divide the characters by one fixed
member. Their ratios are distinct characters of $G/H$. Across the
$q_i$ consecutive labels this is a Vandermonde matrix of full column
rank, up to nonzero row and column factors. The assertion follows for
each class separately. Multilinearity in the operators now forces
$P$ to vanish identically, contradicting its choice.
\end{proof}

\begin{lemma}\label{lem:multiplicity}
The multiplicities satisfy
\[
              \sum_i q_i\le\min\{n-1,m\tau(h)\}.
\]
In particular an upper bound for the extension length is
\begin{equation}\label{eq:mainext}
              t(L+1)+n\frac{\tau(h)}{hb}.
\end{equation}
\end{lemma}
\begin{proof}
The first estimate follows from $q_i\le d_i$. For the other estimate,
characters of $H$ of a given order are Galois conjugate. Their
multiplicities in any one rational layer are equal. Sum the
multiplicities for one representative of each order dividing $h$.
This bounds the maximum on that layer. Over all layers each
representative occurs at most $m$ times. Formula \eqref{eq:mainext}
follows from Lemma~\ref{lem:two}.
\end{proof}

Two useful sufficient conditions for extension length at most $n$ are
\begin{equation}\label{eq:easy}
 \begin{array}{ll}
  2t(L+1)\le n &\text{if }b\ge2,\\
  4t(L+1)\le n &\text{if }h\ge3.
 \end{array}
\end{equation}
For the latter use $\tau(h)\le 3h/4$ for $h\ge3$, since all proper
divisors are at most $h/2$, with $h=3$ checked separately.
A unit generator gives $h=b=1,L=0$ directly, so
\eqref{eq:two} proves the length-$n$ bound also in that case.

\section{Short relations and the quotient}\label{sec:lattice}

Take distinct nonzero generators $a_1,\ldots,a_l$. For $l\ge2$ consider
the lattice of relations
\[
 \Lambda=\ker\big(\pi_0:\Z^l\longrightarrow G,\quad
               x\longmapsto\textstyle\sum_i x_i a_i\big).
\]
It has determinant $n$. Write $\lambda_1\le\cdots\le\lambda_l$
for the successive minima in the $\ell^1$ norm and choose independent
relations $v_j$ of these lengths in order. Put
$Q=\prod_{j<l}\lambda_j$.

\begin{lemma}\label{lem:lattice}
With $D$ the directed diameter for these generators, one has
\[
  \prod_{j\le l}\lambda_j\le l!\,n,\qquad
  D\le\sum_{j\le l}\lambda_j,\qquad Q\le l\,l!\,n/D .
\]
There are a quotient $G/H\simeq\Z/m\Z$ and an integer $b\ge1$
satisfying \eqref{eq:fibres} with
\begin{equation}\label{eq:rel}
        hb\le Q,\qquad L+1\le 3Q,\qquad
        \frac{1}{hb}\le\frac{2D+1}{n}.
\end{equation}
Every generator projects to a residue with a representative in
$[-b,b]$.
\end{lemma}
\begin{proof}
The first bound is Minkowski's second theorem
\cite[(2)]{Minkowski} for the cross-polytope of volume $2^l/l!$.
For the diameter bound, reduce any integral vector in the basis
$v_j$ over $\mathbb R$ by subtracting integral combinations so that
the remaining coefficients have absolute value at most $1/2$.
Every coordinate of the remainder is integral. In coordinate $i$
add the common shift $\floor{\sum_j |(v_j)_i|/2}$. All coordinates
are now nonnegative, and their sum is at most $\sum_j\lambda_j$.
The shift translates the whole set of residues in $G$, preserving
coverage. These vectors give positive words. The last minimum is
at least $D/l$, giving the bound on $Q$.

Take a primitive integral normal $u$ to $v_1,\ldots,v_{l-1}$. Choose
the sign so that $b=\max_i|u_i|$ occurs as a positive coordinate.
Let $K$ be the integral kernel of $x\mapsto u\cdot x$ and put
$H=\pi_0(K)$. The map $x\mapsto u\cdot x$ is onto $\Z$ and
$u\cdot\Lambda=m\Z$, since its quotient by the relation image
identifies with $G/H$. Thus the projected generators have labels $u_i$.

The cofactor vector of the first $l-1$ relations is, up to sign,
\[
     [K: \textstyle\sum_{j<l}\Z v_j]\,u .
\]
Indeed a basis of $K$ followed by a vector pairing to one with $u$
is a unimodular basis. Passing to the given relations multiplies all
maximal minors by the indicated index. This index is divisible by
$h$, since the relations are in the kernel of the surjection
$K\to H$. Hadamard's inequality bounds the minors by $Q$.
This gives $hb\le Q$.

Apply the same shifted parallelepiped construction in the span of
the first $l-1$ relations to all integral vectors of $K$.
It yields representatives of one common translate of $H$ at cost
at most $\sum_{j<l}\lambda_j\le Q$. Each $\lambda_j\ge2$ since
no distinguished generator is zero, and the sum of two integers
at least two is at most their product.

To obtain the consecutive quotient labels, first write $j\bmod b$
as a positive sum of at most $b-1$ of the $u_i$ modulo $b$.
This is possible by primitivity and a shortest path on the $b$
residues. Its actual integer value $z$ satisfies $|z|\le b(b-1)$.
Add copies of the generator with value $b$ until reaching
$j+b(b-1)$. The total cost of this part is at most
\[
 (b-1)+\frac{j+b(b-1)+b(b-1)}{b}.
\]
This is $j/b+3(b-1)$. The common translate of $H$ costs
at most $Q$ when $h\ge2$ and costs zero when $h=1$.
In the former case $b\le Q/2$, so $L+1\le Q+3b-2\le 3Q$.
In the latter $L+1\le 3b-2\le3Q$.
The offset from the common shift and $b(b-1)$
is independent of $j$.
Finally a word of length at most $D$ has projected signed sum between
$-bD$ and $bD$. Therefore $m\le2bD+1$, which proves the last
inequality of \eqref{eq:rel}.
\end{proof}

\section{Diameter and the extremal threshold}

We need two elementary estimates for generating alphabets.
When working with a smaller distinguished alphabet $B\subseteq A$
we may still use every discarded letter as an extra letter. This
preserves synchronization even if the automaton would fail to
synchronize after outright deletion of the discarded letters.

\begin{lemma}\label{lem:thinning}
For a generating alphabet $B\subseteq G\setminus\{0\}$,
\begin{equation}\label{eq:kneser}
             D(B)\le 1+\frac{2n}{|B|+1}.
\end{equation}
For an inclusion-minimal generating set of size $l\ge2$ one also has
\begin{equation}\label{eq:factorial}
               D(B)/n\le 1/(2(l-1)!).
\end{equation}
\end{lemma}
\begin{proof}
Put $B_0=B\cup\{0\}$ and $k=D(B)-1$. If $k=0$ the first
claim holds. Otherwise $kB_0\ne G$ since it is the ball of radius
$k$. Let $K$ be its translation stabilizer. Kneser's theorem
\cite{DeVos} gives
\[
   |kB_0|\ \ge\ k|B_0+K|-(k-1)|K|.
\]
Indeed in $G/K$ every partial sum up to $k$ has trivial stabilizer,
since a period persists under addition. Apply the two-set theorem
successively there. As $B_0$ contains $0$ and generates, $B_0+K$
contains at least two cosets. Hence $n>|kB_0|\ge k|B_0|/2$.

For the second estimate each indispensable generator has a private
prime $p$ dividing $n$ and every other generator, but not that one.
This follows by taking a prime divisor of the index of the subgroup
generated by the others. Such primes are distinct.
In any ordering of the generators let $v_i$ be the factor by which
the successive subgroup orders increase. Then $\prod_i v_i=n$,
and $v_i$ is at least the corresponding private prime by reduction
modulo that prime. Lifting one cyclic quotient after another shows
that $D(B)\le\sum_i(v_i-1)$. The ratio
$\sum_i(v_i-1)/\prod_i v_i$ is nonincreasing in each argument when
the others are at least two and $l\ge2$. After sorting the arguments
their lower bounds are $2,3,\ldots,l+1$. Substituting these gives
\eqref{eq:factorial}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
It remains to prove \eqref{eq:fine}. We use
$\tau(u)\ll_\eta u^\eta$ for every $\eta>0$. Indeed for all
sufficiently large primes $p$ one has $a+1\le 2^a\le p^{\eta a}$
for $a\ge1$, and for each of the finitely many smaller primes the
ratio $(a+1)/p^{\eta a}$ is bounded uniformly in $a$.

For large $n$ put
\[
       r=\floor{\frac{\log n}{4\log\log n}},\qquad
       \delta=\frac{D}{n}+\frac{\log\log n}{\log n}.
\]
Both $r!$ and $(r-1)!$ are $n^{1/4+o(1)}$, by summing $\log j$
and comparing with its integral. Choose an inclusion-minimal
generating subset of $A$. If it has size greater than $r$,
\eqref{eq:factorial} gives diameter at most $n/(2r!)$ on the subset.
The bound $t(D(B)+1)$ from Section~\ref{sec:layers} then gives
extension length at most $n^{3/4+o(1)}$ for every $S$.

Otherwise enlarge the minimal subset to a subset $B$ of size
$l=\min\{r,|A|\}$. For $l=1$ we have $D=n-1$ and the unit-generator
case of Lemma~\ref{lem:two} suffices. For $l\ge2$ put $D'=D(B)$.
If $B=A$ this equals $D$. Otherwise \eqref{eq:kneser} gives
$D'\le1+2n/(r+1)$. In both cases $(2D'+1)/n\ll\delta$.
If $D'\le n^{1/2}$ the elementary layer bound suffices again.
Else Lemma~\ref{lem:lattice} gives
\[
           Q\le r\,r!\, n/D'\le n^{3/4+o(1)} .
\]
Thus \eqref{eq:mainext} and \eqref{eq:rel} yield an extension of
length at most
\[
 \begin{aligned}
   3\tau(n)Q+n\frac{\tau(h)}{hb}
   &\ll_\epsilon n^{3/4+o(1)}+
              n\left(\frac1{hb}\right)^{1-\epsilon}\\
   &\ll_\epsilon n\delta^{1-\epsilon}.
 \end{aligned}
\]
In the first line we used $h^\epsilon\le(hb)^\epsilon$.
The estimate absorbs all earlier cases since
$\delta\ge(\log\log n)/\log n$. Formula \eqref{eq:iterate}
proves \eqref{eq:fine}. The equivalence now follows from the
lower bound in \eqref{eq:rough}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:structure}]
If $R(A)/n^2$ has positive limsup, pass by
Theorem~\ref{th:main} to a subsequence with $D\ge c n$ for some
$c>0$. By \eqref{eq:kneser}, $l=|A|$ is bounded in terms of $c$.
For $l=1$ identify the generator with $1$. Otherwise apply
Lemma~\ref{lem:lattice} directly to the entire alphabet. Both $h$
and $b$ are bounded by $Q\le l\,l!/c$.
Conversely, the prescribed quotient requires $2CD+1\ge m\ge n/C$,
and the lower bound \eqref{eq:rough} applies.
\end{proof}

\begin{corollary}\label{cor:nonunit}
Suppose that the alphabets contain no unit. Unless $n=2m$ with
$m$ odd and the alphabet contains both the involution and an
element of order $m$, every nonempty proper subset in every
synchronizing completion admits an extension of length at most
\[
                         3n/4+o(n).
\]
In particular $R(A)\le (3/4+o(1))n^2$ outside this exception.
\end{corollary}
\begin{proof}
Use the same choice of distinguished set as in the preceding proof.
The elementary cases give $o(n)$, and the remaining case has
$t(L+1)=o(n)$. If $b\ge2$ then $\tau(h)/(hb)\le1/2$, and if
$h\ge3$ it is at most $3/4$. For $h=b=1$ some generator is a unit.
For $h=2$, $b=1$ the generators project to $0,\pm1$ modulo $m$.
If $m$ is even every lift of a generator of the quotient is a
unit. If $m$ is odd all nonunit lifts of the two nonzero labels
have order $m$, so generation requires the involution.
\end{proof}

The exception here records a limitation of the estimate. We return
to the exact length-$n$ bound in Section~\ref{sec:exact}.

\section{Inverse-closed translation alphabets}\label{sec:symmetric}

An inverse letter changes the averaging problem. It permits a
symmetric interval of samples on the quotient. Character inversion
preserves each rational layer, which prevents a character chosen on
one layer from being the inverse of a character on a different layer.
This observation allows an average over a ball of half the previous
radius.

\begin{theorem}\label{th:symmetric}
Suppose $A=-A$. Uniformly over all such generating sets and all
synchronizing completions, every nonempty proper set has an extension
of length at most
\begin{equation}\label{eq:half}
           n/2+O_\eta(n^\eta)\qquad(\eta>0).
\end{equation}
If $A$ contains a unit, $\floor{n/2}+\tau(n)-1$ suffices.
Consequently
\[
 \max_{\substack{A=-A\\\langle A\rangle=G}} R(A)
             =\frac{n^2}{2}+O_\eta(n^{1+\eta}).
\]
\end{theorem}

We first establish a signed version of the simplex identity. Write
$|j|_1=\sum_i|j_i|$ for $j\in\Z^t$.

\begin{lemma}\label{lem:signed}
For integers $m\ge2$ and $t\ge1$, put $M=\floor{m/2}$.
There are positive weights $w_0,\ldots,w_M$ depending only on
$m,t$ such that
\begin{equation}\label{eq:radial}
     \sum_{\substack{j\in\Z^t\\|j|_1\le M}}
             w_{M-|j|_1}\prod_i\lambda_i^{j_i}=0
\end{equation}
whenever the $\lambda_i$ are nontrivial $m$th roots of unity and
$\{\lambda_i,\lambda_i^{-1}\}$ are disjoint for distinct positions.
\end{lemma}
\begin{proof}
Let $\alpha=1$ for even $m$ and zero otherwise. Put $\beta=1$
for even $t$ and zero otherwise. Define $w_k$ by the formal series
\[
            W(z)=\frac{(1+z)^{\alpha+2\beta}}
                          {(1-z)(1-z^2)^\beta}
                         =\sum_{k\ge0} w_k z^k .
\]
All its coefficients are strictly positive. For a single frequency
we have
\[
 \sum_{j\in\Z}\lambda^j z^{|j|}
          =\frac{1-z^2}{(1-\lambda z)(1-\lambda^{-1}z)} .
\]
Thus the sum in \eqref{eq:radial} is the coefficient of $z^M$ in
\[
 F(z)=\frac{(1+z)^{\alpha+2\beta}(1-z^2)^{t-\beta}}
  {(1-z)\prod_i(1-\lambda_i z)(1-\lambda_i^{-1}z)} .
\]
We claim $N(z)=(1-z^m)F(z)$ is a polynomial. In the denominator,
every factor except possibly $1+z$ occurs at most once, and all
divide $1-z^m$. If some $\lambda_i=-1$, the resulting double
factor is covered by $1-z^m$ together with $1-z^2$ in the numerator,
since $t-\beta\ge1$.

For a polynomial $P$ of degree $k$ put $P^*(z)=z^kP(1/z)$.
Each quadratic frequency pair in the denominator is reciprocal.
The ratio $(1-z^m)/(1-z)$ is also reciprocal. The factor $1+z$
is reciprocal while $1-z^2$ is anti-reciprocal. Since $t-\beta$
is odd, this gives $N^*=-N$. Explicitly the degree is
\[
         m-1+\alpha+2\beta+2(t-\beta)-2t=2M .
\]
Hence the central coefficient vanishes. As $M<m$, the coefficients
of $z^M$ in $F$ and $N$ agree, proving the claim.
\end{proof}

Allow an offset $c$ as before, but now suppose the cost of every
lift of $c+j$ is at most
\begin{equation}\label{eq:signedcost}
           L+|j|/b\qquad(-\floor{m/2}\le j\le\floor{m/2}).
\end{equation}
The two representatives of the antipodal label in even order do no
harm, since the weights in the argument are positive.

\begin{lemma}\label{lem:signedbound}
Under \eqref{eq:signedcost}, the extension length is at most
\begin{equation}\label{eq:signedbound}
 t(L+1)+\frac{1}{b}\max\left\{
      \floor{m/2},\ \sum_i\floor{q_i/2}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Assume there is no such extension and take the nonzero function
\eqref{eq:path}. Again average over the lifts independently.
If some layer has no $H$-fixed character the average vanishes
everywhere, including when $m=1$. Otherwise $m\ge2$. Each surviving
frequency comes from a character trivial on $H$. Its inverse is in
the same $X_i$ because that layer is rational. Therefore the
frequencies at different positions obey precisely the disjointness
assumption of Lemma~\ref{lem:signed}. The common offset changes the
scalar coefficient of a term and has no effect on this argument.

All averages with $\sum_i|j_i|\le\floor{m/2}$ are nonpositive by
\eqref{eq:signedcost}. Their positive weighted sum is zero by
\eqref{eq:radial}, so each vanishes. For every positive integer $d$
let
\[
       I_d=\{-\floor{d/2},\ldots,d-1-\floor{d/2}\}.
\]
The box $\prod_i I_{e_i}$ is in this ball, because
$\sum_i e_i\le m-1$. Vandermonde interpolation on these consecutive
intervals gives zero average everywhere. This completes the first step.

The second step uses $\prod_i I_{q_i}$. Its total absolute radius
is at most $\sum_i\floor{q_i/2}$. The values at all lifts are
nonpositive and average to zero, so each is zero. Restriction to
$H$ followed by the Vandermonde argument on the consecutive
intervals $I_{q_i}$ spans each layer as in Lemma~\ref{lem:two}.
This contradicts the choice of the path.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:symmetric}]
When the alphabet contains a unit, its inverse is also available.
Identify this unit with $1$ and apply Lemma~\ref{lem:signedbound}
with $h=b=1$, $L=0$ and $q_i=d_i$. Since $\sum_i d_i\le n-1$,
this proves the stated bound.

In general choose a minimal distinguished list $B$ of size $l\ge2$.
We form the filtration using all of $A$, and use $B$ to select
short relations. Put $D'=D(B)$ and $\tau=\tau(n)$.
If $D'\le n/(2\tau)$, the bound $t(D'+1)\le n/2+\tau$ suffices.
Otherwise \eqref{eq:factorial} implies $(l-1)!<\tau$, so
\[
       Q\le l\,l!\,n/D'<2l^2\tau^2.
\]
Apply Lemma~\ref{lem:lattice} to $B$. The same quotient now permits
\eqref{eq:signedcost} with $L+1\le3Q$. Indeed use the common
translate of $H$ of cost at most $Q$ from that proof. To reach an
integer $j$ first realize its residue modulo $b$ in at most $b-1$
steps of $B$, obtaining a signed sum $z$ with $|z|\le b(b-1)$.
Now add $|j-z|/b$ copies of the step $b$ or $-b$, both available
in $A$. Thus the extra cost is at most $|j|/b+2(b-1)$. As $b\le Q$
this gives the asserted bound with the same offset for all $j$.

Now $\sum_i q_i\le n-1$. Lemma~\ref{lem:signedbound} gives length
at most
\[
                  \frac{n}{2b}+3\tau Q
               \le \frac n2+6l^2\tau^3 .
\]
Since $l\le\log_2 n$ by successive subgroup growth and
$\tau(n)\ll_\epsilon n^\epsilon$ for all $\epsilon>0$, the error
is $O_\eta(n^\eta)$ for every $\eta>0$. Formula \eqref{eq:iterate}
proves the upper bound for the reset threshold.

For the lower bound take $A=\{1,-1\}$. For odd $n$ the element
$d=(n-1)/2$ is a unit. For $n=2u$ with $u$ even take $d=u-1$.
For $n=2u$ with $u\ge3$ odd take $d=u-2$. In both even cases $d$
is odd and coprime to $u$. The distance of $-d$ is always at least
$n/2-2$. Proposition~\ref{prop:lower} gives the matching leading
coefficient $1/2$.
\end{proof}

\begin{corollary}\label{cor:primeorder}
For prime $n$ and every generating alphabet $A$,
\[
               R(A)=n-1+(n-2)D(A).
\]
In particular for odd prime $n$ the maximum over inverse-closed
generating alphabets is exactly $n(n-1)/2$.
\end{corollary}
\begin{proof}
Every nonzero residue is a unit. Take $-d$ at distance $D(A)$
in Proposition~\ref{prop:lower}. For the upper bound, $\tau(n)=2$
in \eqref{eq:rough}, and $1+(n-2)(D+1)=n-1+(n-2)D$.
In the inverse-closed case the two directions of any generator
give diameter at most $(n-1)/2$, attained by $A=\{1,-1\}$.
\end{proof}

For prime order this upper bound also follows directly from
Steinberg's diameter estimate \cite[Theorem 9.5]{ACS}. At composite
order different characters can enter the filtration at different
times. The signed identity lets one still use the two directions of
each step without having to sample a complete cycle on each layer.

\section{Sharp asymptotics for prescribed integer steps}
\label{sec:steps}

A family of directed circles may have many short jumps and no
unit letter. In that case the largest jump determines the leading
term in a useful range. In the next theorem all inverses, when
present, are supplied among the distinguished letters.

\begin{theorem}\label{th:steps}
Let $B$ be a nonempty set of positive integers with $\gcd(B)=1$,
write $b=\max B$, and assume $2b<n$. Form two alphabets modulo $n$,
\[
              A_+=B\bmod n,\qquad A_\pm=(B\cup(-B))\bmod n .
\]
Then, with absolute constants in the error terms,
\begin{align}
                 R(A_+)&=\frac{n^2}{b}+O(n b\tau(n)),\label{eq:forward}\\
                 R(A_\pm)&=\frac{n^2}{2b}+O(n b\tau(n)).\label{eq:twoway}
\end{align}
Both estimates are asymptotic equivalents when $b^2\tau(n)=o(n)$.
If $B=\{1,\ldots,b\}$, the two error terms can be
replaced by $O(n\tau(n))$.
\end{theorem}
\begin{proof}
For the positive alphabet, every word of length $k$ has a lift to an
integer between $0$ and $kb$. Consequently $\ell_{A_+}(-1)\ge(n-1)/b$.
Taking $d=1$ in Proposition~\ref{prop:lower} gives
\[
                   R(A_+)\ge n-1+\frac{(n-2)(n-1)}b.
\]
For the inverse-closed alphabet a word of length $k$ has a lift in
$[-kb,kb]$. Choose the unit $d$ of unsigned circular distance at
least $n/2-2$ from zero as in Theorem~\ref{th:symmetric}. We have
\[
                   R(A_\pm)\ge n-1+\frac{(n-2)(n/2-2)}b .
\]
These estimates have the correct leading terms even when $b$ grows.

For the upper bounds use $H=0$, so $q_i=d_i$. Every residue modulo
$b$ is a sum of at most $b-1$ members of $B$, since $\gcd(B)=1$.
The sum $y$ as a nonnegative integer is between $0$ and $b(b-1)$.
For $0\le j<n$, choose $y\equiv j\bmod b$ and add copies of $b$
to reach $j+b(b-1)$. The number of steps is at most
\[
                         2(b-1)+j/b .
\]
This verifies \eqref{eq:fibres} with the common offset
$b(b-1)\bmod n$. In \eqref{eq:two} one has
$\sum_i(q_i-1)=w-t\le n-1-t$. Hence the extension cost is at most
\[
                        (2b-1)t+(n-t)/b .
\]
For the signed alphabet, choose $y\equiv j\bmod b$ for signed
$j$ and add copies of $b$ or $-b$ as required to reach $j$ itself.
This costs at most $2(b-1)+|j|/b$, so
\eqref{eq:signedbound} gives the extension bound
\[
                       (2b-1)t+\floor{n/2}/b .
\]
Using \eqref{eq:iterate} and $t\le\tau(n)-1$ proves both formulas.

In the interval case, taking as many maximal jumps as possible and
then the remainder realizes $j\ge0$ in $\lceil j/b\rceil$ letters.
The signed version realizes $j$ in $\lceil |j|/b\rceil$ letters.
Both cost conditions now hold with $L=1$ and offset zero.
This proves the last assertion.
\end{proof}

For example, take $B=\{2,3\}$ along multiples of six. Neither
prescribed letter generates the state group. Equations
\eqref{eq:forward} and \eqref{eq:twoway} give respective limiting
ratios $1/3$ and $1/6$ to $n^2$. Both lower bounds need just one
singular letter. In particular the factor of two separating the
two averages is attained on alphabets having no unit. For a growing
interval of jumps the estimates give a different regime. If
$b=\floor{n^\gamma}$ for fixed $0<\gamma<1$, the threshold
divided by $n^{2-\gamma}$ tends to $1$ for $A_+$ and to $1/2$ for
$A_\pm$, since $\tau(n)=n^{o(1)}$.

The hypothesis $\gcd(B)=1$ is a normalization of the integral
step sizes. If the common divisor $g$ is greater than one and
$\gcd(g,n)=1$, multiplication by $g^{-1}$ modulo $n$ conjugates
the entire completion problem to the one for $B/g$. The leading
term then uses $b/g$. This illustrates why the quotient identification
in Theorem~\ref{th:structure} is allowed to depend on the alphabet.

\begin{corollary}
For every fixed real number $\gamma$ with $0<\gamma<1$, the maximum
of $R(A)$ over all generating alphabets with at least $n^\gamma$
distinct nonzero letters has order $n^{2-\gamma+o(1)}$. The same
assertion holds with inverse closure required.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:thinning} gives $D(A)\le1+2n^{1-\gamma}$.
Use \eqref{eq:rough} and the divisor estimate for the upper bound.
For the lower bound take an interval of $\lceil n^\gamma\rceil$
steps, adding their inverses when required. Theorem~\ref{th:steps}
applies for all sufficiently large $n$.
\end{proof}

\section{The exact bound and reductions in the number of generators}
\label{sec:exact}

From now on the distinguished generators form an inclusion-minimal
list of size $l$. We prove the first assertion of
Theorem~\ref{th:exact} for an arbitrary fixed $S$. The unit-generator
case was proved after Lemma~\ref{lem:multiplicity}. Thus assume $l\ge2$.
Write
\[
          R_0=n/\varphi(n),\qquad r=\#\{p:p\text{ prime},\ p\mid n\}.
\]
In particular $r\ge l$. We may assume $D>\varphi(n)$ by
Lemma~\ref{lem:local}. We first record two ways to exploit small
amounts of slack in the proof.

\begin{lemma}\label{lem:last}
If at most one element requires more than $\varphi(n)$ letters and
$D\le\varphi(n)+1$, then an extension of length at most $n$ exists.
\end{lemma}
\begin{proof}
If the order-$n$ block contributes to $e$, any layer has
$d_i+e\ge D$. If it occurs on a layer, the same holds for that layer
unless $e=0$ and the layer consists of just that block. In this
last case let $z$ be the possible exceptional element. For subgroups
$H_1,H_2$ of distinct prime orders use the sum of the indicators of
the complements of $z+H_1$ and $z+H_2$. The weights are positive
except at $z$. Each primitive character sums to zero on both cosets
and on the group. All translations except $z$ span on the block,
since the group sum acts by zero. Lemma~\ref{lem:local} applies with
$L=\varphi(n)$.
\end{proof}

\begin{lemma}\label{lem:prime}
Suppose a generator has prime order $h$ and another projects to a
generator modulo its subgroup $H$. Then the length-$n$ extension
bound holds.
\end{lemma}
\begin{proof}
Use the powers of the second generator as quotient labels.
All nontrivial $H$-characters occur in layer $i$ with the same
multiplicity $f_i$. Thus $d_i=e_i+(h-1)f_i$ and
$q_i=\max\{e_i,f_i\}$. If $e_i=0$ for some layer, use all $H$
shifts of the first $q_i$ powers, starting at exponent zero. They
span by the fibre argument of Lemma~\ref{lem:two} and the uniform
average kills the layer. Their cost is at most
$h-1+q_i-1\le(h-1)q_i=d_i$, so the local test applies.

Otherwise $t\le m-1$ for $m=n/h$. In the first average of
Lemma~\ref{lem:two} take $L=h-1,b=1$. The cost is at most
$m+t(h-1)\le n$. In the second average omit $H$ shifts on any
layer fixed by $H$, because the operator there is independent of the
lift. This costs $q_i=d_i$ including the extra letter. On a mixed
layer the cost including the extra letter is
\[
          h-1+\max\{e_i,f_i\}\le e_i+(h-1)f_i
\]
since $e_i,f_i\ge1$. Summing gives at most $w\le n-1$ for this
second step.
\end{proof}

By Lemma~\ref{lem:lattice}, $Q<l\,l!\,R_0$. In view of
\eqref{eq:easy}, \eqref{eq:rel} and \eqref{eq:layers}, the inequality
\begin{equation}\label{eq:shortcut}
                     12 Q\tau(n)\le n
\end{equation}
suffices. The possible exceptions $b=1,h\le2$ give a unit or the
involution case of Lemma~\ref{lem:prime}, as in the proof of
Corollary~\ref{cor:nonunit}.

\subsection{Totient and divisor estimates}

We have
\begin{equation}\label{eq:number}
 R_0\le r+1,\qquad
 \frac{\varphi(n)}{\tau(n)}
       =\prod_{p^a\parallel n}\frac{p^{a-1}(p-1)}{a+1}.
\end{equation}
The first assertion follows by bounding the $j$th prime below by
$j+1$ in the factors $p/(p-1)$. For fixed $r$, the second ratio
is smallest at the product of the first $r$ primes, since each factor
is increasing in $p$ and nondecreasing in $a$. The minima for
$r=5,6,8$ are respectively $15,90,6480$, obtained by multiplying
$(p-1)/2$ over these primes.
The analogous minimum of $n/\tau(n)$ follows by the same argument.

If a distinguished generator has order $x$, positive quotient paths
followed by powers of that generator give
\begin{equation}\label{eq:cyclic}
                      D\le x+n/x-2.
\end{equation}
If this right side is at most $\varphi(n)+1$, at most one point can
cost more than $\varphi(n)$. To see this, fix one shortest quotient
representative per coset. A quotient point at distance $n/x-1$ is
unique if it exists, since a shortest path to it visits the whole
quotient. Only the last power following that path can be exceptional.
Thus Lemma~\ref{lem:last} applies in this situation.

\subsection{At least four generators}

For $l=4$, the private primes in Lemma~\ref{lem:thinning} give
$D/n\le13/210$ by using $2,3,5,7$. Hence $R_0>210/13$.
For $l\ge5$ we have $R_0>2(l-1)!$ by \eqref{eq:factorial}.
In both cases $r\ge l+4$. We claim that
\[
                    \varphi(n)/\tau(n)\ge 12 l\,l!.
\]
At $l=4$ this follows from the eight-prime value. In passing from $l$
to $l+1$ the minimum at $l+4$ primes gains a factor at least $l+4$,
since the $j$th prime for $j\ge2$ is at least $2j-1$.
This dominates $(l+1)^2/l$. The bound on $Q$ now implies
\eqref{eq:shortcut}.

\subsection{Three generators}

If $r=3$, private primes give $D/n\le7/30<4/15\le1/R_0$,
contrary to the standing assumption. For $r=4,5$ take the generator
with the largest private prime. Its order $x$ is at least five
and its index at least six by the two other private primes.
Convexity in \eqref{eq:cyclic} gives
\[
              D\le n/5+3\le\varphi(n).
\]
Here $R_0\le35/8$, $n\ge210$ for four primes and
$R_0\le77/16$, $n\ge2310$ for five.

For $r\ge6$, $Q<18R_0$ and $\lambda_3>\varphi(n)-Q$ since
$\lambda_1+\lambda_2\le Q$. As $\varphi(n)\ge90\cdot2^r$,
\eqref{eq:number} gives $18R_0/\varphi(n)<1/40$. The product bound
therefore yields
\[
              Q<\frac{6R_0}{1-18R_0/\varphi(n)}<7R_0.
\]
Now \eqref{eq:shortcut} follows from $84<90$.

\section{Two generators}\label{sec:two}

Here the arithmetic of a single relation makes the length estimates
more precise. A relation is an integral pair whose indicated linear
combination of the two generators is zero. We first use a shortest
nonzero relation. After permuting the coordinates and fixing the sign
we may take its primitive normal to be $(b,\pm a)$ with
$0\le a\le b$ and $\gcd(a,b)=1$. As in
Lemma~\ref{lem:lattice}, let $H$ be the image of the integral kernel
of this normal, $h=|H|$ and $m=n/h$. Write
\[
                \lambda=\lambda_1,\qquad B=hb.
\]

\begin{lemma}\label{lem:pair}
One has $\lambda=h(a+b)$ and
\begin{equation}\label{eq:pair}
 L+1\le\lambda-a/b,\qquad
 D<n/B+\lambda-1,\qquad
 \lambda\le\min\{2B,\sqrt{2n}\}.
\end{equation}
For any nonzero relation one may use its primitive normal and
the actual order $h$ of the image of the primitive kernel vector.
The same statements then hold with $\lambda=h(a+b)$, except for
the square-root estimate.
\end{lemma}
\begin{proof}
The integral kernel has a generator of norm $a+b$. Its image has
order $h$, so $h$ times this vector is the shortest relation in
that direction. This proves the length formula and also shows that
$h$ divides the gcd of the two coordinates of any relation in that
direction. The first $h$ multiples, starting at zero, represent $H$.
By shifting each negative coordinate enough to make all multiples
nonnegative we represent a common translate of $H$ at cost at most
$(h-1)(a+b)$.

On the quotient, if the normal is $(b,a)$ aim at $j+a(b-1)$.
Choose $k\in[0,b-1]$ with $ka\equiv j+a(b-1)\pmod b$,
then use the first generator to cover the remaining nonnegative
multiple of $b$. For the normal $(b,-a)$ aim at $j$, taking $k$
with $-ka\equiv j\pmod b$ and adding $(j+ka)/b$ copies of the
first generator. In both cases the cost is at most
$j/b+(b-1)(1+a/b)$. Including the common translate gives
\[
 L+1\le (h-1)(a+b)+(b-1)(1+a/b)+1=h(a+b)-a/b.
\]
Now $D\le L+(m-1)/b<n/B+\lambda-1$.
The final bounds follow from $a\le b$ and, for a shortest relation,
$\lambda_1^2\le\lambda_1\lambda_2\le2n$.
\end{proof}

When $B\ge6$ for a shortest relation this gives
\begin{equation}\label{eq:six}
             D<\max\{n/6+11,\ 2\sqrt{2n}-1\}.
\end{equation}
For $6\le B\le\sqrt{n/2}$ use convexity of $n/B+2B-1$.
For $B\ge\sqrt{n/2}$ use $\lambda\le\sqrt{2n}$ directly.

\subsection{At least five prime factors}

By Lemma~\ref{lem:lattice}, $\lambda<4R_0$, and
$\lambda_2>\varphi(n)-\lambda$. Since
$\varphi(n)\ge15\cdot2^r$ and $R_0\le r+1$,
\[
         \lambda<\frac{2R_0}{1-4R_0/\varphi(n)}<3R_0 .
\]
Thus $4t\lambda<n$ by the five-prime estimate
$\varphi(n)/\tau(n)\ge15$. Equation \eqref{eq:easy} applies using
\eqref{eq:pair}, with the same exceptions as after
\eqref{eq:shortcut}.

\subsection{At most two prime factors}

Here $\varphi(n)\ge n/3$. If a generator has order
$3\le x\le n/3$, \eqref{eq:cyclic} gives
$D\le x+n/x-2\le n/3+1\le\varphi(n)+1$. The observation after
\eqref{eq:cyclic} finishes this case. Otherwise each order is two
or $n/2$. Generating without a unit then requires the involution,
so Lemma~\ref{lem:prime} applies.

\subsection{Four prime factors}

Here $R_0\le35/8$ and $n\ge210$. A generator of order and index at
least five gives $D\le n/5+3\le\varphi(n)$ by \eqref{eq:cyclic}.
Orders two and three are covered by Lemma~\ref{lem:prime}, since
with two generators the other one generates the quotient.
For order four take $h=4$, $L=3$ and $b=1$. In
\eqref{eq:two} the term $\sum_i(q_i-1)$ is at most $3n/4-t$
by Lemma~\ref{lem:multiplicity}. The length bound is at most
$3t+3n/4\le n$ since $n/\tau(n)\ge210/16>12$.

Thus both indices belong to $\{2,3,4\}$. They are relatively prime
since together the two elements generate, so their unordered pair
is $\{2,3\}$ or $\{4,3\}$. The coordinate of each generator in a
relation must be divisible by the other generator's index, as is seen
by reducing the relation modulo that index.

If $B\ge6$, the right hand side of \eqref{eq:six} is at most
$\varphi(n)$, since at $210$ both terms are at most $8n/35$ and
their ratios to $n$ decrease thereafter. Hence $B<6$.
The larger absolute coordinate of a shortest relation is $B$.
Neither coordinate vanishes since each order exceeds five. Thus the
absolute coordinates are $2,3$ or $4,3$ in some order. They are
coprime, giving $h=1$, $b\ge3$ and $\lambda\le7$.
Now \eqref{eq:mainext} gives length at most
$7\tau(n)+n/3<n$.

\section{The remaining three-prime case}\label{sec:three}

There are two distinguished generators and $\varphi(n)\ge4n/15$.
Suppose some generator has both order and index at least four.
If both are at least five then \eqref{eq:cyclic} gives
$D\le n/5+3\le\varphi(n)+1$ since $n\ge30$.
If one is four then $4\mid n$, hence $n\ge60$ and
$D\le n/4+2\le\varphi(n)+1$. In both cases the right hand side of
\eqref{eq:cyclic} qualifies for Lemma~\ref{lem:last}.
Orders two and three are covered by Lemma~\ref{lem:prime}.
It remains to handle indices two and three.

\subsection{A saving in the number of layers}

\begin{lemma}\label{lem:saving}
If there is no extension of length at most $n$, the number of layers
in the present case satisfies $t\le\tau(n)-5$.
\end{lemma}
\begin{proof}
First, a layer consisting entirely of blocks of prime order passes
the test of Lemma~\ref{lem:local}. For each prime $p$ present choose
a distinguished generator nonzero modulo $p$ and take the uniform
sum on its first $p$ powers starting at the identity. The convolution
of these sums has length at most $\sum_p(p-1)=d_i$ and kills the
layer. Its support spans. Indeed, fixing the power for $p$ and summing
over all the other powers annihilates the other blocks and is
invertible as a multiplier on the order-$p$ block. This last fact
follows from the geometric sum of a $p$th root over a length coprime
to $p$. Varying the power for $p$ separates its characters by Fourier
inversion. All convolutions here have strictly positive weights on
their supports.

Each layer must therefore use at least one composite order. There
are $\tau(n)-4$ such orders. If there are that many layers, the
order-six block is in a layer whose remaining blocks have prime order.
The generators modulo six have orders three and two, since their
indices are two and three. Every element modulo six can be reached
in three steps, and just one needs three. If the order-two or
order-three block occurs on the layer, use all six quotient elements
with uniform weights, choosing one shortest lift of each. These
operators span and average to zero on the blocks of orders dividing
six in the layer. They cost at most three, which is bounded by the
dimension contributed by those blocks.

Otherwise the only block of order dividing six is the primitive one
of dimension two. Use the two complementary coset weights of
Lemma~\ref{lem:last} on the group of order six, omitting its unique
point at distance three. The cost is two. The supports of the two
summands have sizes three and four. Their total weight can be seven
or ten by doubling the summand of size three. These operators span
and annihilate in the weighted sum on the primitive block.

If the third prime $p\ge5$ is absent from the layer, this suffices.
If present, choose a total weight prime to $p$, possible for six and
for at least one of seven and ten. The sum of the chosen lifts acts
invertibly on the order-$p$ block. Indeed, if its multiplier vanishes
at a primitive $p$th root, its integral polynomial of residues modulo
$p$ is divisible by the $p$th cyclotomic polynomial, forcing its total
weight to be divisible by $p$. Convolve this sum with the interval
of $p$ powers used above. Averaging over the interval isolates the
blocks of orders dividing six, since its length is coprime to six.
Averaging over the earlier weights isolates order $p$. Varying the
unsummed terms gives spanning on each part and the full average
vanishes. The extra cost $p-1$ is exactly the dimension of the
added block. Lemma~\ref{lem:local} again gives a contradiction.
\end{proof}

\subsection{Large orders}

Write $n=6s$. Multiplication by a unit normalizes the generators to
$2$ and $3z$ with $z$ a unit modulo $2s$. Indeed dividing the first
generator by two gives a unit modulo $n/2$, whose inverse lifts to a
unit modulo $n$ by choosing odd parity when necessary. A relation with
absolute coordinates $(3u,2v)$ exists exactly when
\begin{equation}\label{eq:cong}
                     u\equiv \pm zv\pmod{s}.
\end{equation}

Suppose $n\ge120$. The right side of \eqref{eq:six} is at most
$4n/15$, by comparison at $120$ and the decreasing ratios.
Consequently $B<6$. The orders of the generators exceed five.
By divisibility of relation coordinates the absolute coordinates are
$(3,2)$ or $(3,4)$. Hence $h=1,b\ge3,\lambda\le7$.
By \eqref{eq:mainext} it is enough to show $7t+n/3\le n$.

In fact $n/(\tau(n)-5)\ge21/2$ in this range. For the exponent
patterns $(1,1,1)$ and $(2,1,1)$ this follows from $n\ge120$.
For $(3,1,1)$ and $(2,2,1)$ the least possible orders are $120$
and $180$, giving ratios $120/11$ and $180/13$. Every other pattern
dominates one of the last two up to permutation. Increasing one
positive exponent multiplies $n$ by at least two and $\tau(n)$ by
at most $3/2$. Thus the ratio cannot decrease once $\tau(n)\ge10$.
This proves the required inequality by Lemma~\ref{lem:saving}.

\subsection{Small orders}

For completeness we give the small-order argument directly.
Since $s<20$ has a prime factor $p\ge5$ and no prime factors
outside $\{2,3,p\}$, the possibilities for $s$ are
\[
                5,7,10,11,13,14,15,17,19 .
\]
For $n=78,84,102,114$ the totients are $24,24,32,36$ respectively.
The right side of \eqref{eq:six} is at most $\varphi(n)+1$
in each case, so its strict inequality gives $D\le\varphi(n)$ if
$B\ge6$. The alternatives $(3,2)$ and $(3,4)$ again give
$7t+n/3\le n$ since $t\le7$.

For the other five orders let $z_0$ be the smaller of the residues
of $z,-z$ in $[0,s-1]$. It is coprime to $s$. The table lists, in
the same order as the middle column, an absolute relation for each
possibility. Entries follow by dividing the coordinates by three and
two and using \eqref{eq:cong}.
\[
\begin{array}{c|l|l}
 n & z_0 & \text{absolute coordinates}\\ \hline
 30 & 1,2       &(3,2),(3,4)\\
 42 & 1,2,3     &(3,2),(6,2),(3,4)\\
 60 & 1,3       &(3,2),(9,2)\\
 66 & 1,2,3,4,5 &(3,2),(6,2),(9,2),(3,6),(3,4)\\
 90 & 1,2,4,7   &(3,2),(6,2),(3,8),(3,4)
\end{array}
\]
For example $s=11,z_0=4$ gives $3z_0\equiv1\pmod{11}$ and thus
$(3,6)$, while $s=15,z_0=4$ gives $4z_0\equiv1\pmod{15}$ and
$(3,8)$. No shortest-relation assumption is needed for this table.

For $(3,2)$ and $(3,4)$ we have $h=1$. The respective sufficient
bounds in \eqref{eq:mainext} are $5t+n/3\le n$ and $7t+n/4\le n$.
They follow from $t\le3$ at $30,42,66$ and $t\le7$ at $60,90$,
noting that at $60$ only the first is needed. For $(6,2)$, $h$
divides two and cannot be one since the primitive normal has a
coordinate of absolute value one, which would give a unit.
Thus $h=2$, $b=3$ and $L+1\le8$. The bound $8t+n/3\le n$ holds
at $42,66,90$.

Finally $(9,2)$ gives $D<n/9+10$ at $60,66$, hence
$D\le\varphi(n)$ in both cases. For $(3,6)$ at $66$ one has $h=3$
since $h=1$ would again give a unit. Here $D<66/6+8<20$.
For $(3,8)$ at $90$, $D<90/8+10<24$. This exhausts the possibilities
and proves the extension assertion of Theorem~\ref{th:exact}.
Applying \eqref{eq:iterate} gives $1+n(n-2)=(n-1)^2$.

\section{Further questions}

For every fixed bound on $\tau(n)$ the two sides of
\eqref{eq:rough} have the same order of magnitude, $nD$.
Does an absolute constant $C$ suffice in $R(A)\le C nD$ for
all cyclic groups and all translation alphabets? The loss in the
first estimate comes from paying for the diameter separately on
each rational layer. The two averages avoid this separate payment
on the quotient, though the cost of reaching the fibres still
depends on the number of layers.

One test case for sharper constants is $n=2m$ with $m$ odd and
translations by $2$ and $m$. The diameter is $m$ and the unique
point requiring $m$ steps is $m-2$ modulo $2m$. This point is a
unit. Proposition~\ref{prop:lower} therefore gives a completion of
threshold $n-1+(n-2)m$. The exact length-$n$ result applies, while
the multiplicity estimate for the order-two subgroup allows the full
cost $n$ in its leading term. Determining the asymptotic maximum for
this alphabet would clarify the role of the exception in
Corollary~\ref{cor:nonunit}.

\end{document}